\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Combining columns and nowhere-zero vectors in dimension twenty-six},
 pdfauthor={Nazeeh Abdul-Hadi}}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathcal E}
\newcommand{\spn}[1]{\langle #1\rangle}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\PG}{PG}
\begin{document}

\title[Combining columns and nowhere-zero vectors]{Combining columns and nowhere-zero vectors in dimension twenty-six}
\author{Nazeeh Abdul-Hadi}
\date{December 26, 2026}

\begin{abstract}
We prove the affine Alon--Jaeger--Tarsi assertion over
the five-element field through dimension twenty-six.
In one part of the proof we combine columns of a parity
check matrix using indeterminate multipliers. Nonvanishing
on the kernel survives this substitution, and a successful
extension of a short column list gives the needed rank
bound for the generic combination. In another part we
study products of eleven to thirteen linear forms. Their
coefficients impose simultaneous restrictions on a space
of shifts. We give the geometric arguments and finite
calculations separately.
\end{abstract}
\maketitle

\section{Introduction}
The conjecture of Alon, Jaeger and Tarsi \cite{AT} asks
whether every invertible matrix over a finite field with
at least four elements maps some nowhere-zero vector to
a nowhere-zero vector. A vector is nowhere zero if none
of its coordinates vanish. The following is our result.

\begin{theorem}\label{main}
Let $1\le n\le26$, let $A\in\GL_n(\F_5)$ and let
$a,b\in\F_5^n$. There is $x\in\F_5^n$ with
\[
              x_i\ne a_i,\qquad (Ax)_i\ne b_i
                       \quad(1\le i\le n).
\]
\end{theorem}

For nonprime fields see \cite{AT}. For prime fields
see \cite{NP,PW} and the results covering all primes
at least seven \cite{Seven,WP,Jafari}. For small orders
at five see \cite{TCS,Oli,RSI}. We use the equivalence
of the homogeneous and affine assertions at fixed order
\cite{RSI,Piv}. The earlier papers
\cite{Small,Supports,Proj,Coll,Fibr,Piv,Res,Inc,Crit,Cubic,Polar}
give the inputs at five, in particular affine avoidance
through order twenty-five and homogeneous avoidance
with one additional nonzero form through order twenty-one.
The case of five in unbounded dimension remains open in
this work.

\section{The projected problem}\label{initial}
Suppose the homogeneous assertion fails in order twenty-six
and take the list $M$ of the coordinate forms and the rows
of a counterexample. In their span $V$ they are two
labelled bases. A witness for a list of vectors is a
linear functional nonzero on all its members. Here that
functional would be evaluation at a vector satisfying the
homogeneous assertion. Thus $M$ is blocking, meaning it
has no witness.

For a subspace $S$ write
\[
     \delta(S)=2\dim S-|M(S)|
\]
for its slack, counting the labels in $S$ with
multiplicity. Its surplus is $-\delta(S)$. An affine
problem allows one arbitrary forbidden value per label.
A list of nonzero vectors with maximum surplus zero
splits into two independent lists by matroid partition
\cite{Ed}. Completing them to bases and applying
\cite[Theorem~1.1]{Cubic} solves the affine problem
through rank twenty-five. In particular a witness on
a nonzero subspace of maximum surplus extends. Extend
arbitrarily and then solve in the quotient, which
has nonpositive maximum surplus by subtraction.
For homogenization replace a label $v$ with forbidden
value $a$ by $v-az$ and adjoin the new basis vector $z$
as a label. A witness rescales to value one on $z$.

We use these homogeneous results from \cite{Small,Proj,Res,Crit,Polar}.
\begin{itemize}
\item $\E(21)$ gives avoidance through rank twenty-one
at maximum surplus at most one. In these ranks we
can allow surplus two if attained only in dimension
one or dimensions three through sixteen. We call this
the surplus test. Indeed solve a smallest space
attaining two using \cite[Lemma~3.1]{Proj} and the
corresponding exclusions through rank sixteen, then
extend.
\item In ranks five through eleven, total surplus
three with proper surplus at most two, and proper
equality only above dimension two, permits a witness.
This follows by recognition \cite[Lemma~9.1]{Small},
with \cite[Lemma~6.1]{Crit} in rank eleven, and the
exclusions through \cite[Theorem~1.1]{Polar}.
\end{itemize}
These tests can be used in an ambient space within
the rank bound, checking all its subspaces.

\subsection{Bounds on proper subspaces}

The evaluation code consists of the words of values on
$M$ of linear functionals on $V$. Write $d_i$ for
the minimum size of the support of an $i$-dimensional
subcode. Thus a subspace of codimension $i$ misses at
least $d_i$ labels. A pencil is a two-dimensional
subcode. The girth is the minimum weight of a nonzero
relation on the labels.

\begin{lemma}\label{slack}
We have girth at least five, $d_1\ge8$ and $d_2\ge12$.
In proper subspaces of dimension at least three the slack
is at least three. It is at least four in dimension seven
and from dimension eleven on, and at least five from
dimension sixteen on.
\end{lemma}
\begin{proof}
For the bounds through slack four use the proof of
\cite[Lemma~2.1]{Cubic}, from
\cite[Sections~2 and~3]{Fibr} and \cite[Lemma~4.1]{Piv}.
We give the rank changes. Smaller orders give the
initial slack, girth and distance bounds. For eight in
rank five the two-axis contraction has rank twenty-three
with nonpositive maximum surplus. Other slack-two spaces
of rank $u\ge3$ give the single-axis test in rank
$27-u\le21$ with maximum surplus one. The weight-six
contraction has rank twenty-four and nonpositive
maximum surplus. At weight seven the rank is twenty-three
with total surplus zero and proper surplus at most one.
Equality requires rank at most twenty-one since otherwise
there is a hyperplane of slack at most three, contrary
to distance six.

Slack three in rank seven gives the two-axis contraction
in rank twenty-one with maximum surplus one. At rank
$u\ge11$ and slack three put $k=26-u$. The Griesmer
bound at distance eight on $2k+3$ positions gives
$k\ge5$, so the single-axis test uses $\E(21)$ locally
and the surplus test in rank $k+1\le16$.

In the pencil argument the common kernel has dimension
twenty-four. At support ten the one-pair and two-pair
tests give $43$ labels in rank $23$ or $42$ in rank
$22$. At support eleven the two pairs or the triple
with the extra coefficient label give $42$ in rank
$22$, and the triple and pair without that label give
$41$ in rank $21$ or $22$. All have nonpositive total
surplus. The first test has nonpositive proper surplus
after simplifying lines, and in the others proper surplus
one has rank at most twenty-one. As in the cited proofs,
surplus two above rank sixteen is impossible by high-rank
slack four. The exceptional plane argument is unchanged.
This gives $d_2\ge12$.

Now take $S$ of rank at least sixteen and slack four.
The $2k+4$ outside labels, for $k=26-\dim S$, support
a $k$-dimensional subcode. Hence $6\le k\le10$ since
$d_1\ge8$ and $d_k\ge d_2+k-2$ for $k\ge2$, by imposing
one zero at a time. As in \cite[Lemma~5.1]{Crit}, if the
outside span has rank $k+u$, its intersection with $S$
has dimension $u\ge2$. At most $2u-4$ outside labels
are coloops, meaning deletion lowers that rank. This
follows by removing all such labels and applying the
two-basis bound. Choose two nonzero vectors of the
intersection such that after any one outside deletion
one of them belongs to the remaining span. Split the
coloops into two sets of size at most $u-1$, imposing
the corresponding hyperplane conditions separately.
Solve locally requiring both vectors nonzero by
$\E(21)$ and the slack bounds, simplifying lines.

Contract the local kernel on $S$ and merge the local
labels to one axis. This gives rank $k+1$ and surplus
three. For a proper preimage $F$ containing $S$ the
new surplus is $3-\delta(F)$. If $F$ misses part of $S$
and $F+S$ is proper it is at most $4-\delta(F+S)$.
Otherwise $F$ is a hyperplane missing at least two
outside labels by the choice of the two vectors. The
surplus is then at most two in dimension $k$. The
second test above excludes this case, since a witness
after contraction always lifts.
\end{proof}

\subsection{Groups and checks}

By the root lemma of Wu and Peng \cite{WP} as in
\cite[Section~2.2]{Cubic}, there is a proper subspace
$U$ spanned by labels and integers $q,h$ as follows.
Let $a=\dim U$, $k=26-a$. Group the labels outside $U$
by direction modulo $U$, normalizing to a common image
within each group. If there are $k+c$ groups and their
sizes $p_i$ sum to $w$, then
\begin{equation}\label{root}
 \begin{gathered}
  0\le h\le q,\quad 1\le a\le1+2q+h,\quad
  k+c\le47-5q-h,\\
  w=2k+\delta(U)\le26+k-h .
 \end{gathered}
\end{equation}
Indeed the product of all labels is zero in
$\mathrm{Sym}(V)/(v^5:v\in V)$, or a highest monomial
survives reduction by $X_i^5=X_i$, giving a witness.
Use a minimal vanishing subproduct and restore omitted
labels as in \cite[Section~1]{Inc}. The root bound
$5+5q+h\ge 2a+3$ ensures properness. In particular
$0\le c\le22-3q$, so $q\le7$ and $k\ge4$.

For a local witness on $U$, extend arbitrarily and
correct by a functional killing $U$. On the groups
the corrections are the words of a linear code of
dimension $k$. Write it as the kernel of a rank-$c$
matrix $H$ with $k+c$ columns. A group of size $p_i$
initially gives at most $p_i$ forbidden values for
the corresponding coordinate. Call a group of weight
one, two or three a unit, double or triple, respectively.
A local identification makes two forbidden values
coincide. We often solve $Hy=z$ for arbitrary targets
and lists of the resulting sizes, allowing fixed
choices at discarded coordinates. Identifications
are chosen before the forbidden values are determined.

Any nonzero dependence on the columns of $H$ has weighted
support at least eight, and two independent ones have
union of weight at least twelve. Indeed repeat entries
with their original weights and insert zeros on $U$
to get evaluation words. Every nonzero row word of $H$
has support at least three, since it is a relation on
distinct nonzero projected directions. Write the weights
in increasing order. The two support bounds imply
\begin{equation}\label{prefix}
 \sum_{i=1}^{c+1}p_i\ge8,\qquad
 \sum_{i=1}^{c+2}p_i\ge12,\qquad
 \sum_{i=1}^{c-2}p_i+p_{c+4}+p_{c+5}\ge8 ,
\end{equation}
the last for $c\ge2$, $k\ge5$. For the last inequality
project the checks modulo the first $c-2$ columns.
If they are independent two of the next seven columns
have dependent images. Otherwise the first columns
already give a dependence.

We use the coefficient test from \cite[Section~4.2]{Cubic}.
For column forms $L_i(X)=H_i^{\mathsf T}X$, it suffices
that $\prod L_i^{e_i}$ have nonzero coefficient at
$\prod X_j^4$, with each exponent $e_i$ smaller than
the list size at $i$, and $\sum e_i=4c$. By multinomial
expansion this coefficient differs by a nonzero scalar
from the coefficient at $Y^e$ in the product of the
fourth powers of the row forms of $H$. Apply the
Combinatorial Nullstellensatz \cite{CN} to
$\prod_j(1-((HY)_j-z_j)^4)$. Either form of the
coefficient test works for every $z$.

\subsection{Local identifications}\label{identifications}

Call the labels in $U$ marks. Choose differences within
normalized groups, always using a forest of edges in
each group. A connected component of the forest on at
least two vertices will be called a block. Killing
the span $K$ of the differences saves at least one
exclusion per edge. The original weights in the two
support bounds do not change.

\begin{lemma}\label{merging}
For $a\le19$, an unmarked span of at most three such
differences can be killed by a local witness. In
particular any specified pair or any specified triple
within one group can be identified. Among six doubles
one can identify the members of two of them and among
ten doubles the members of three.
\end{lemma}
\begin{proof}
For rank one or two of $K$, the quotient of the marks
has maximum surplus at most one by girth and slack
three. Use $\E(21)$. A single pair or all three members
of one triple have unmarked difference span by girth.

Recall the exclusion of \cite[Lemma~5.1]{Piv}.
In dimensions five and six slack four is impossible
in the presence of three outside pairs with distinct
common directions, differences in the subspace and
two differences spanning an unmarked line. The
rank check of \cite[Section~2.3]{Cubic} works here
with affine rank at most twenty-one. After splitting
at positive proper surplus or selecting a value for
the third double, the homogenized ranks are at most
twenty-one. At nonpositive proper surplus and total
surplus at most one the homogenization can have rank
twenty-two, but only nonpositive total surplus. Solve
a proper subspace of surplus one by $\E(21)$ and
extend, or use affine avoidance if there is none.

Suppose $\dim K=3$. For $K\subsetneq F\subseteq U$
the surplus in the image is $6-\delta(F)\le3$.
Adjoin the representatives of the $b$ blocks, adding
at least $3+b$ labels in at most $b\le3$ dimensions.
This stays proper and gives $\delta(F)\ge6-b$.
We need $\delta(F)\ge5$ for $\dim F=5$, and at
least four for $\dim F=6$. For $b=1$ this is
immediate. For $b=2$ use also slack four in rank
seven if the five-space gains two dimensions.
For $b=3$ a loss of dimension already gives
$\delta(F)\ge5$. Otherwise the pairs have distinct
directions modulo $F$. Adjoining just enough
representatives to reach dimension seven gives
$\delta(F)\ge4$. Equality is excluded by the
preceding three-pair result.

Consequently, after simplifying lines, surplus two
in dimension two and surplus three in dimensions
three and four are impossible, the last by slack
four in rank seven. Any smallest space of surplus
three has dimension five through seven by the
higher slack bound. Use recognition and extend.
Otherwise the surplus test applies since the local
quotient has rank at most sixteen.
For the existence of the two and three unmarked
choices among six and ten doubles, apply
\cite[Lemma~4.2]{Fibr} and \cite[Lemma~5.2]{Piv}
as in \cite[Lemma~2.2]{Inc}. Their geometric choices
use girth, slack three, the bound at seven and the
three-pair exclusion just checked. The unmarked
two-difference argument also works for six differences
chosen from a fixed member in each group.
\end{proof}

\begin{lemma}\label{heavy}
For $a\le19$, let $5\le p\le7$ be the size of one
group. After choosing $b$ other doubles whose
differences span no mark, with $b+p-4\le3$,
one may identify them and reduce this group to at
most four forbidden values at the same time.
\end{lemma}
\begin{proof}
Start with these $b$ differences. Suppose we have made
$j<p-4$ identifications in the group and have an
unmarked span $K$ of dimension at most $b+j$.
If there is an unused pair of blocks or singletons
whose representatives already coincide modulo $K$,
join them. Otherwise let $l\ge1$ be the dimension
of the differences in this group modulo $K$.
The space generated by $K$ and all these differences
has dimension at most $b+j+l$. It contains at most
\[
              2(b+j+l+1+b)-3-p-2b\le 2l-2
\]
marks, by adjoining one representative of the group
and one for each double. The enlarged space is proper
and has rank at least three by girth. An affinely
independent subset of size $l+1$ in the group modulo
$K$ gives $\binom{l+1}2>2l-2$ distinct pair directions.
One can therefore enlarge the unmarked span. Continue
until $j=p-4$ and apply Lemma~\ref{merging}.
\end{proof}

\subsection{The initial projections}
For $q\le2$ apply \cite[Lemmas~4.3 and~4.4]{Piv}
as in \cite[Section~2.3]{Cubic}. We give the updated
parameters. At $a\le2$ no merger is possible by girth.
At $q=1$ we have $a=3+h$, slack three and at least
$7-h$ differences from fixed members in the groups.
Two identifications leave at most one total surplus and
nonpositive proper surplus in the affine problem. At
positive surplus after simplification at least $5-h$
doubles remain, enough to solve on doubles down to rank
twenty and homogenize for $\E(21)$.

For $q=2$ the affine auxiliary problem of nonpositive
proper surplus can now use ranks four through twenty-five
and at most sixteen directions above rank. At total
surplus $b=1,2,3$ after simplification require rank at
least fifteen if $b=3$. In rank $l$ there are at least
$l+b-16$ doubles, so solve on doubles to reach rank at
most fifteen. For $b=3$ at least one double remains.
Homogenize and apply the surplus test in rank at most
sixteen. Here $3\le a\le7$, $\delta(U)\le5$ and there
are at least $18+h-2a\ge6$ differences. After two
identifications total surplus is at most three and proper
surplus at most two. A maximizing proper space of positive
surplus has dimension at most nineteen, since its
preimage has slack at most four and codimension at least
four by distance and Griesmer. If its surplus is two
the dimension is at most seven by slack four in high
rank. Thus the same homogenization argument applies.
The exceptional plane of six directions gives a preimage
of slack three in dimension at most nine, still with
at least six differences since at least six directions
disappear. Slack three uses just two identifications
and the auxiliary affine result. This excludes $q\le2$.

\subsection{Integer profiles}\label{profiles}

Here are all counts by \eqref{root} and \eqref{prefix},
including unused budget. For each $q,h,a$ try each
number of directions from $k$ to $47-5q-h$. Starting
with budget $52-a-h$, choose positive integer weights
in nondecreasing order, each at most the remaining
budget divided by the number of unfilled positions
including the current one. Test each prefix as soon as
available. The program \texttt{profiles.py} counts
$22\,552$ candidates. Some need not be realizable.
\begin{center}
\begin{tabular}{ccl}
\toprule
$q$&$c$ in order&Counts\\
\midrule
3&$10,\ldots,13$&$9920,5511,2696,979$\\
4&$4,\ldots,10$&$15,20,20,20,20,20,2752$\\
5&$4,\ldots,7$&$84,138,126,84$\\
6&$3,4$&$1,136$\\
7&$1$&$10$\\
\bottomrule
\end{tabular}
\end{center}

\section{Sparsity after projection}\label{peeling}

Write $s,t,g$ for the numbers of units, doubles and
larger groups, $e$ for the excess over two of the larger
groups and
\[
       b=\delta(U)-e,\qquad s=2c-b,\quad d=t+g=k-c+b .
\]
We treat $q=3$, and also $q=4$, $c=10$ when $b\le6$.

In any further quotient of dimension $l\ge2$ with at
most $2l+7$ nonzero labels there are at least $l+10$
directions. Otherwise, by \eqref{prefix} applied there,
the lightest $c'+2\le11$ positions must have weight
at least twelve in total. Thus the last $l-2$ have
weight at least two each, impossible. In particular,
a subspace of the first quotient carrying at least
twice its dimension plus $e$ labels, with codimension
at least two, contains at most its dimension plus
$c-10$ directions, since $b\le7$.

For $q=3$ we have $k\ge16$, $c\le13$ and
$\delta(U)\le7$. At $q=4$, $c=10$ we have
$k=17-h\ge13$ and $\delta(U)\le9$.
In either case $d\le k-3$. The span of the $d$
nonsingletons has preimage of slack at most $b$, so
$b\ge3$. The direction bound gives rank at least
$d-(c-10)$, so the preimage has rank at least
$26-c+b-(c-10)\ge13$. Therefore $b\ge4$. At $q=4$
the nonsingletons are independent and span no unit
by the same direction bound. We have
\[
 \begin{array}{c|cc}
    &e\text{ at most}&t\text{ at least}\\
 q=3&7-b&2b-4\\
 q=4&9-b&2b-6 .
 \end{array}
\]

Identify the members of $j=b-4$ doubles, using
Lemma~\ref{merging}. Indeed $j=2$ has at least six
doubles and $j=3$ has at least ten. At most one group
has weight $p>4$, and then $j+p-4\le3$, so apply
Lemma~\ref{heavy}. Treat the identified doubles as
units. Let $D$ consist of the other $d-j$ nonsingletons.
Write $d-j-\mu$ for its rank and $\eta$ for the number
of units in its span, including identified doubles.
We get
\[
 \mu+\eta\le c-10,\qquad 2\mu+\eta\le b-4 .
\]
For the second inequality its preimage has rank
$26-c+4-\mu\ge14$ and slack at most $b-2\mu-\eta$.
Thus $\mu\le1$, and positive $\mu+\eta$ is possible
only at $q=3$.

If $\mu+\eta>0$, solve on $D$ and those $\eta$ units.
For $\eta\le2$ this is exactly the argument of
\cite[Proposition~3.1]{Cubic}. To recall it, when
$\mu=0$ each unit value depends on at least two
independent choices. At $\eta=1$, $e\le2$ leaves a
nonconstant choice, and at $\eta=2$, $e\le1$ gives
failure probabilities at most $1/3$. At $\mu=1$
there is one equation using at least three entries
of $D$, solvable by Cauchy--Davenport since $e\le1$.
If also $\eta=1$, then $e=0$ and the solutions span
the affine hyperplane, as proved there.

The new possibility $\eta=3$ forces $e=\mu=0$.
Shrink the lists on $D$ to three elements. Each
has a unique center, the midpoint of the other two.
Each failure probability is at most $1/3$. Equality
for a linear combination of at least two uniform
choices requires the value at their centers. Indeed
for two choices equality requires one scaled list to
be the reflection of the other about half the target,
so the centers sum to the target. Conditioning on
any further choices then gives strict inequality if
another coefficient is nonzero. If all three bounds
are equalities the failures have the center tuple in
common. Their union still has probability less than one.

If $\mu=\eta=0$, reserve a double in $D$ and solve
on the others. There is a double left since $t>j$.
Keep two distinct exclusions there, adding one if
necessary. In either case no unsolved direction lies
in the solved span. The residual affine rank $l$ and
surplus $b'$ are
\[
 (l,b')=\begin{cases}
 (c-4+\mu,4-2\mu-\eta)&\mu+\eta>0,\\
 (c-3,4)&\mu=\eta=0.
 \end{cases}
\]
Thus $6\le l\le10$. The solved directions account
for at least twice their rank plus $e$ original labels.

For a proper hyperplane distance eight gives residual
surplus at most $b+2-8\le1$. For a proper space of
dimension $i\ge1$ and codimension at least two pass
to its preimage in the first quotient. If that space
has surplus less than $e$, residual surplus is negative.
Otherwise it contains at most $i+3$ unsolved positions
counted as directions in the first quotient, by the
direction bound. At most one has two exclusions.
Thus the surplus is at most $4-i$, improving to
$3-i$ without the double. In dimension one the
direction of a reserved double carries no other
position, by $\mu=\eta=0$ before reservation.

Homogenize with a new label $z$. A subspace containing
$z$ loses one unit of surplus relative to its projection,
so has surplus at most one over a proper projection.
One missing $z$ projects injectively, taking at most
one exclusion at the double, so also has surplus at
most one over a proper projection after simplifying
lines. Over the full projection either case gives
surplus at most three. Apply the surplus test or solve
a smallest space of surplus three by recognition
in rank $l$ or $l+1$ and extend. This excludes all the
cases in this section.

\section{Systems covered by the earlier tests}\label{earlier}

At $q=4$ and $4\le c\le9$ we have
$k\ge13$ and $2c-9+e\le s\le2c-8$ by the profiles.
Use \cite[Section~4.3 and Sections~7--8]{Cubic}.
For clarity, projecting the checks modulo the $c-3$
lightest columns at $c\le6$ leaves at least twelve
distinct points in a plane with no four collinear,
which is impossible by \cite[Lemma~7.1]{Proj}.
Indeed the projected-away weight is at most three,
and we omit a possible triple. At $c=7$ there are
five units and at least fifteen doubles, impossible
by projecting away those units, or six units and at
least thirteen doubles. In the latter case use ten
doubles as in \cite[Section~8]{Piv}. At $c=8$
there are seven units and at least fourteen doubles,
or eight and at least twelve. These meet the tests
of \cite[Section~6]{Inc}. At $c=9$ there are nine
units and at least thirteen doubles, or ten units
and at least eleven. Retain all units and doubles and
use the nine-check argument of \cite{Cubic}.
The uses of homogenization there are within rank
$k+1\le19$. The row-support condition before discards
is unchanged. In all three applications a discarded
triple has at least two choices and occurs only
at the higher unit count for its $c$. For choosing
targets we can still require nonzero values on up
to three lifts of unit relations. Such lifts of
three-term relations are nonzero by girth. Adjoining
the three labels and simplifying lines gives maximum
surplus at most one by the slack bounds, so use
$\E(21)$ in local rank at most thirteen.

At $q=5$, $4\le c\le6$, the hypotheses of
\cite[Sections~4.3--6]{Cubic} hold in local rank
at most sixteen. For $c=4$ we have no units, at least
eleven doubles and $e\le3$, so the nine-column test
applies. For $c=5$ we have $s\le2$, $e\le s+1$
and at least $14-2s$ doubles, enough for the three
tests $F_0,F_1,F_2$ in \cite[Section~5]{Inc}.
For $c=6$ there are one to four units,
$e\le s-1$ and at least $17-2s$ doubles.
In each of these applications at $q=5$ a group above four
has size five. It can occur only where these tests
require no other identification, so identify one
pair there.

\section{The seven checks and their polynomial}\label{seven}

Consider $q=5$, $c=7$. There are at least seventeen
positions. With $s$ units, $t$ doubles and excess $e$ over
two on larger groups, the bounds give
\[
 3\le s\le6,\qquad e\le s-3,\qquad t\ge20-2s.
\]
Keep every unit and $20-2s$ doubles, keeping all doubles
when $s=3$. Discarded coordinates are still available in
a preliminary equation if needed. In the main argument
they will simply be fixed to permitted values. A group of
size five can occur only at $s=6$. Lemma~\ref{heavy}
permits an identification there even when one prescribed
double must also be identified.

\subsection{Short rows}

We will use the following consequence of \cite[Section~6]{Cubic},
with the two weighted support bounds on column dependencies.
Six checks on four units and at least eight available doubles
are solvable for every target. On three units and at least
ten available doubles the same is true if the row space has
minimum support at least two and the rank is six.
Here available means that the local identifications of
\cite[Lemma~2.2]{Cubic} can be made among the doubles.
To check the latter assertion at the stated endpoints,
the case of eight doubles in a four-space in the cited
argument uses only the two-position minimum when there are
no larger groups. Otherwise retain any ten doubles.
If every nonzero functional hits at least four retained
positions or uses all three units, the certificate $S_3$
there applies after three identifications. A functional
failing this test cannot vanish on all units, since three
units and four doubles in rank five violate the pencil bound.
If it hits one unit, solve its equation using also a
participating double, leaving two units and eight doubles.
If it hits two units, solve with them, leaving one unit
and nine doubles. In each case the remaining columns span
the five-space by the exclusion of eight doubles in
dimension four, so \cite[Lemma~5.1]{Cubic} applies.

Suppose first that $s=3$ and some nonzero functional
vanishes on the units and hits at most four doubles.
Or suppose $s=4$ and it hits at most one unit and at most
$4-2i$ retained doubles, where $i$ is the number of units
hit. Use this as the first equation, allowing discarded
positions to participate. The full system has minimum
row support three and at most one triple, so
Cauchy--Davenport solves this equation. If four units
remain, the other six checks admit the first test above.
Otherwise we have three units and at least ten retained
zero doubles. These columns span the hyperplane since
three units and four doubles cannot lie in rank five.

The only difficulty would be a second equation supported
at a single one of these remaining positions, in addition
to any positions set aside. That position is a unit by
the same rank-five bound. In this case solve both equations
together before fixing the positions set aside.
For $s=3$ all participating lists have size at least three.
The two rows have minimum support three on their union.
Parallel columns fill a direction and the other equation
is then solvable by Cauchy--Davenport. With distinct
directions there are at least four, and the four squared
columns suffice as in \cite[Section~6]{Cubic}. For $s=4$
in the case with three units remaining, the two participating
unit columns are independent. Take them as axes and make
uniform independent choices in the other lists. Each
determined unit value depends on at least two choices, at
least one with list size at least three, so it fails with
probability at most $1/3$. Complete in the five-space with
two units and eight doubles by \cite[Lemma~5.1]{Cubic}.
The ranks required there follow from the support bounds,
since two units and four doubles in rank four violate the
pencil bound.

If $s=5$ and a nonzero functional hits just one unit and
no retained doubles, solve its equation first on the full
list. The sum of list sizes minus one per position is
at least $6+1-e\ge5$. Complete on four units and ten doubles.

\subsection{A necessary identity}\label{normidentity}

Put the units on the first $s$ axes of the check space.
This is possible since any dependence among them would
have weight less than eight. On the retained doubles let
the rows of the matrix give linear forms
\[
       M_1,\ldots,M_s,\quad L_1,\ldots,L_r,\qquad r=7-s,
\]
in variables $Y_1,\ldots,Y_t$, now writing $t$ for the
number retained. Denote the $r$-row matrix of the $L_j$
by $B$. It has rank $r$. Indeed for $s=3,4$ this follows
from the short rows already excluded, and for $s=5,6$
even five units and three doubles in rank six would
violate the pencil bound. Put $W=\ker B$. The $M_i$ are
nonzero on $W$, since otherwise a row would hit just
that unit on the retained system. At $s=3$ use full row
support, at $s=4,5$ use the short row exclusions, and at
$s=6$ use the pencil bound with five units and three doubles.

In the ordinary polynomial ring set
\[
 N=\prod_{j=1}^r L_j^4,\qquad F=\prod_{i=1}^s M_i,
 \qquad I=(Y_j^4,\ Y_j^3Y_l^3:j\ne l).
\]
Failure requires
\begin{equation}\label{required}
                              NF\in I .
\end{equation}
Indeed in the product of fourth powers of the check rows,
the coefficient at exponent three on all unit variables
is $4^sNF$. A monomial outside $I$ uses only exponents
at most two with at most one three. By identifying the
corresponding double if needed, the coefficient test
gives a solution. The choices depend on the matrix alone
and work for arbitrary targets.

We give details of the linear algebra used to test
\eqref{required}. Everything works over any infinite
extension of $\F_5$ as well. Since $L_jN\in I$, multiplication
by $N$ modulo $I$ defines a map
\begin{equation}\label{mapN}
  \mathrm{Sym}^s(W^*)\ \longrightarrow\
     \big(\F_5[Y]/I\big)_{s+4r}.
\end{equation}
Here we restrict polynomials to $W$ by substituting
for any $r$ pivot variables. Write $y_i=Y_i|_W$.
The image $\overline I_s$ of the degree-$s$ part of
$I$ on $W$ is in the kernel. Changes of row basis
of $B$ preserve the map up to a nonzero scalar by
elementary operations, using $L_i^5\in I$. Column
permutations and independent nonzero scalings preserve
all rank statements.

We call an extension of the column list of $B$ successful
in degree $s$ if the resulting map \eqref{mapN} has kernel
exactly $\overline I_s$. We record the calculations used
below.
\begin{center}
\begin{tabular}{ccclrr}
\toprule
$s$&$r$&$t$&Column condition&Cases&Rank\\
\midrule
6&1&8&at most one zero&2&679\\
5&2&10&points of multiplicity at most two&2&714\\
4&3&10&extend nine points of a plane&505&200\\
3&4&10&extend nine points of a three-space&4382&56\\
\bottomrule
\end{tabular}
\end{center}
In the first two rows we assert success on the list
itself. In the last two rows we assert success for at
least one choice of the tenth point for each of the
indicated nine-point lists, specified below.
A projective three-space here has vector dimension four.

Here is the calculation of a rank. Put a basis last,
use its columns as the coordinate vectors and take as
inputs the degree-$s$ monomials in the other variables
outside $I$. All omitted monomials map to zero. Compute
$N$ modulo $I$ by multiplying successively by linear
forms. In the row of output monomial $Y^e$ and column
of input $Y^f$ use the coefficient of $Y^{e-f}$ in $N$,
zero at a negative exponent. Use elimination modulo five.
In the first row the dimension of the domain is $924$,
and that of $\overline I_6$ is $245$, computed separately
by taking the span of
\[
        y_i^4 Z Z',\quad y_i^3 y_j^3\quad(i<j),
\]
with $Z,Z'$ from a basis of $W^*$. In the second row
these dimensions are $792$ and $78$, using $y_i^4 Z$.
In the third they are $210$ and $10$, using the fourth
powers, and in the last $56$ and zero.
For the third row the fourth powers are independent
because of the restriction on lines in the extended
list, as also follows from the separation argument below.
Thus attaining the indicated ranks suffices. In the
second row the two multiplicity patterns are $222220$
and $222211$ up to projectivity.

\subsection{Separating fourth powers}\label{separate}

Write $Y$ for a list of nonzero vectors in a space $D$.
Suppose they are projectively distinct and each subspace
of positive dimension $b$ has at most $4(b-1)+1$ of them.
Then the fourth powers of $Y$ are independent. In fact,
fix $y$ in the list and project the others modulo $y$.
By matroid partition they split into four independent
sets. Take four linear functionals with value one on $y$,
each vanishing on one of the corresponding sets before
projection. Applying the four derivatives separates
$y^4$ with coefficient $4!$.

Here are three division rules in the ordinary polynomial
ring $\mathrm{Sym}(D)$. Let $M$ be nonzero and put bars
for projection modulo $M$. For a product $G=MG'$ suppose
\[
    G\in (y^4,\ y^3 z^3:y,z\in Y,\ y\ne z).
\]
The rules each imply that $G'$ belongs to the analogous
ideal with $M$ included in $Y$.
\begin{enumerate}
\item In degree four require independence of the projected
fourth powers. Reducing modulo $M$ makes every coefficient
zero, so $G=0$.
\item In degree five require the projected list to consist
of distinct points, with at most $2b-1$ in each positive
dimension $b$. If $G=\sum_y y^4 A_y$, then $\bar A_y$
is a scalar multiple of $\bar y$. Indeed repeat the
four-derivative argument with two copies of each other
point modulo $\bar y$. The four independent sets exist
since every rank-$j$ space contains at most $4j$ copies.
Two derivatives vanish on each of the other points, so
their terms are killed. The result for $\bar y$ is
$4!\bar A_y$ modulo $\bar y$. Thus
$A_y=c_y y+d_y M$ and $\sum_y c_y y^5$ is a multiple of
$M^5$ by the Frobenius identity and divisibility by $M$.
Dividing gives the claim.
\item In degree six suppose the projection has dimension
six and the eight projected points have space of relations
of dimension two, represented by a two-row matrix with
nonzero columns of multiplicity at most two in the
projective line. The space
\[
     \sum_y \bar y^4\,\mathrm{Sym}^2(D/\spn M)
       +\spn{\bar y^3\bar z^3:y\ne z}
\]
has dimension $184$ for $222200$, $222110$ and $221111$. This is the same rank
calculation on generators as for $\overline I_6$ above,
using the kernel of the two-row matrix for the space on
which to restrict coordinates. Projectivities realize
all ordered triples of distinct directions, so these
patterns suffice.

There are $8\cdot21+28=196$ generators, hence only
twelve relations. They are accounted for by the two
independent relations on $\bar y$ raised to fifth powers
and multiplied by each of six variables. Independence
as relations follows because multiplication by each
nonzero $\bar y$ is injective on linear forms.
Consequently each mixed coefficient in $G$ is zero.
In its expression $\sum_y y^4 A_y$ we may subtract
lifts of those relations to make each $A_y$ divisible
by $M$. Each subtraction changes the polynomial by a
multiple of $M^5$. This proves the rule.
\end{enumerate}

\subsection{Five and six units}\label{fivesix}

For five units the two-row matrix $B$ has nonzero columns
by the distance bound. No direction has three columns,
since together with the five units they would give a
pencil of weight eleven in rank six. For six units $B$
has at most one zero column for the same reason. Thus
\eqref{required} and the rank calculations give
\[
                   \prod_i M_i|_W\in\overline I_s .
\]
We show that we can divide successively by $s-3$ of
these nonzero factors using Section~\ref{separate}.
The resulting nonzero cubic cannot lie in the indicated
ideal.

For $p$ independent rows vanishing on at least $p+2$
common retained doubles, the union of the unit supports
has size
\begin{equation}\label{sevencommon}
                            u\ge s-6+2p\qquad(1\le p\le3).
\end{equation}
Otherwise there are $7-2p$ common zero units and $p+2$
common zero doubles, a pencil of weight eleven in rank
at most $7-p$. Relations on any specified units and
doubles in $W^*$ correspond exactly to row words
supported there on the retained system, by elimination
of the unit variables. We identify the unit positions
with $M_i|_W$ up to sign.

At five units at most one has its form expressible using
at most two double coordinates, by \eqref{sevencommon}
at $p=2$. Choose two of the other four such that neither
form is a linear combination of the other and at most
one double coordinate. If all pairs failed, the three
equations using the pairs of a star on four vertices
would contradict \eqref{sevencommon} at $p=3$.

At six units project the retained columns modulo any
five of the units. The eight double columns become
nonzero points of a projective line with multiplicity
at most two by the two support bounds. Thus the
degree-six division rule applies with any first
factor. In particular no single unit form is expressible
using two or fewer double coordinates. Call a pair
bad if its forms are dependent modulo one or zero
double coordinates. By \eqref{sevencommon} at $p=2$
bad pairs are disjoint. Complete them to a matching
of three pairs. Choose one unit from each pair to
obtain three independent forms in $W^*$. Indeed the
forms in any $j$ of the pairs have rank at least $j$ by
\eqref{sevencommon} applied to pure unit equations.
For $j=3$, four independent such equations would
put the eight doubles in rank three, also impossible.
Thus an independent transversal exists. For completeness,
for any family of sets whose every $j$ sets span at
least $j$ dimensions, induct on their number. For a
nonempty proper subfamily at equality solve on that
subfamily and then in the quotient by its span.
Otherwise choose any nonzero representative of the
first set and pass to its quotient, since the
remaining proper subfamilies had a dimension to spare.

In both cases, at the degree-five step the eight or ten
double forms together with any previously used unit,
projected modulo the next selected unit, are nonzero
and projectively distinct by the choice of units.
For a subset of rank $b$ the excess of its cardinality
over $b$ is at most three, the nullity of this full
projected list. A violation of the $2b-1$ bound could
only occur at $b=2,3$. Two independent relations on
the subset can be combined to eliminate the one
previous unit if present, giving a relation on double
coordinates alone after projection. Such a relation
is a word on the doubles of the check matrix modulo
all units except the dividing one. At six units it
has weight at least six. At five units a nontrivial
combination of two relations can eliminate the
dividing unit, giving a nonzero row of $B$ of weight
at least eight. This excludes four points in rank two.
Six in rank three would account for the full relation
space, impossible since each double occurs in a
relation in that space. Indeed at five units the
matrix $B$ has no zero column, and at six units this
holds after projecting away five units.

At degree four the same choice guarantees projective
distinctness and nonvanishing after projection, using
also independence of the three chosen units at six.
The total nullity is now four. To get six in a line
would exhaust it, again impossible since at least
eight double positions occur in the relations. In
dimensions $b\ge3$ we have $b+4\le4(b-1)+1$.
Thus the fourth powers are independent and the divisions
give the required contradiction.

\subsection{Combining columns}\label{combine}

We will use a way of reducing the number of columns
without requiring a particular cancellation in $F$.
Keep nine columns of $B$ unchanged, and denote the set
of remaining indices by $J$. Require these nine columns
and the columns in $J$ to span separately. Substitute
\[
                Y_j=\lambda_j Z\qquad(j\in J)
\]
where the $\lambda_j$ are independent indeterminates,
working over the rational function field. The last
column is now a generic linear combination, denoted
by $b$. The substitution takes $I$ into the corresponding
ideal on ten variables, even when both indices of a
mixed generator are combined. It preserves nonvanishing
of any $M_i$ on the kernel. For instance, choose pivot
columns among the nine to identify the kernel before
substitution with the space of the free coordinates.
After substitution those same pivots are used. Substituting
$\lambda_j Z$ for distinct free coordinates is injective on
polynomials in the original free coordinates over
$\F_5$, as is seen by setting $Z=1$.

If any tenth column gives the required rank lower bound
for \eqref{mapN}, so does $b$, by the nonzero minor and
the spanning condition on $J$. In degree three the map
must then be injective. In degree four we will have
independent fourth powers of the ten restricted coordinates,
so the kernel is their span.

\subsection{Nine points and an extension}\label{nineext}

Here are the lists used in the last two rows of the
table of Section~\ref{normidentity}. A frame in rank
$r$ consists of $r+1$ points, any $r$ independent.
\begin{enumerate}
\item In rank three take nine points with multiplicities
at most two and at most five on a line. A frame exists.
Given a basis, either there is a fourth point off its
three sides, or two sides have an additional point each,
or all but one distinct point lie on one line. The second
case gives a frame using the two additional points
and the two noncommon endpoints. The third would give
at most seven positions. Keep one representative up
to projectivity, giving $505$ cases. A tenth point of
multiplicity at most two after insertion is tried off
all five-position lines. The first such trial always
reached rank $200$. A word of the resulting row space
has weight at least five when nonzero. Consequently
the restricted coordinate forms have independent
fourth powers by Section~\ref{separate}, since any
four are independent and total nullity is three.
\item In rank four take nine distinct points containing
a frame with no four on a line and at most six in a
plane. This gives $4382$ cases up to projectivity.
Try further distinct points off the six-point planes.
The rank $56$ is reached on the first trial in $4379$
cases, on the second in one and on the third in two.
\end{enumerate}
For reproducibility, send a frame to the coordinate
points and their sum. Generate the remaining support
in increasing order, testing the incidence bounds.
For each support not yet seen, mark all images obtained
by sending each ordered frame to the fixed one.
Use the linear forms annihilating all but one basis
point as rows of the transformation, each scaled to
take value one on the last frame point. In the plane
case retain the stabilizer of the support, then add
multiplicities, keeping one doubling pattern per orbit.
Only a successful extension matters, so the order of
testing the last points is immaterial to the assertions.

\subsection{Four units}

Here $B$ has rank three with twelve columns. By the
short-row exclusions its minimum row support is at least
five. The columns are nonzero by distance, of multiplicity
at most two by the pencil bound, and at most seven are
on any line. We can put a basis into $J$ so that the
remaining nine columns have at most five on a line.

Indeed consider the lines of weight at least six.
Two such lines meet in at most two positions, and
the union of any three has weight at least the sum
of their weights minus six. Thus if there are three
they each have weight six, the intersections have
weight two each and there is no common position.
There are at most four such lines, since five would
force four distinct doubled intersections on each.
For exactly three take their three intersections.
For four take the intersection of the first two and
the intersection of the other two, then extend to a
basis.
For two lines of weight seven use their intersection
and one point exclusive to each. For weights seven
and six take their intersection, necessarily present,
and one exclusive to each. With two sixes take one
exclusive to each and extend to a basis. With at most
one such line take two points on it if present and
complete to a basis.

Apply the substitution and the plane calculation.
On the resulting kernel the product of the four
nonzero unit forms is a combination of fourth powers
of the ten coordinate forms. We find one unit that
allows the degree-four division of Section~\ref{separate}.

On the nine uncombined positions there must be some
unit whose row $M_i$ cannot be reduced to support
at most one by adding a row of $B$. Otherwise take
three such rows. The remaining unit and at least
six common zero doubles are in rank four, violating
the pencil bound. After combination the chosen form
cannot be expressed by two or fewer coordinate
forms on the new kernel. Indeed if one of them is
the combined coordinate, this follows from the nine
positions alone. If both are on the nine, the row
adjustment is unique on the remaining seven, which
span. Its coefficients are therefore in $\F_5$.
Vanishing in the combined coordinate would force
vanishing on all three originals. This would give
a row involving one unit and at most two of the
twelve doubles, already excluded.

After projecting away this unit form, the coordinate
points are thus distinct and nonzero. Any six on a
line would account for the total nullity four, but
the rows of the combined $B$ already involve every
position. This proves fourth-power separation as
before, a contradiction.

\subsection{Three units}

Here $B$ has rank four on at least fourteen positions.
Its points are distinct and nonzero with no four on
a line by the two support tests after adding the
three units. Every plane misses at least five points
by the short-row exclusion. We show that we can retain
nine containing a frame with no seven in a plane,
leaving the others spanning. Then the last row of
the table and the substitution make \eqref{required}
impossible, since the three nonzero forms have
nonzero product on the new kernel.

We first record a frame observation. Take six points
in a plane and three noncollinear points outside it.
They contain a frame. Normalize the outside vectors
to have the same image modulo the plane. For any
two, let $d$ be the direction of their difference
in the plane. If there is no frame, every independent
triple among the six must have $d$ on a joining line.
Thus the six lie on at most two lines through $d$.
Indeed points in three distinct directions from $d$
must be collinear, and varying them then puts all
points other than $d$ on that same line. This is
impossible by the line bound. Hence there are two
lines with three points each and $d$ is absent.
These two lines are unique since any other line
meets them in at most two points of the six.
Yet the noncollinear outside triple gives distinct
directions $d$, a contradiction.

Let $m$ be the greatest number in a plane $P$. For
$m\ge6$ reserve a spanning set for $J$ as follows.
For $m=6$ take four independent outside points, possible
since at least eight points are outside. For $m=7$
take three noncollinear outside points and one of
$P$ outside their span. For $m=8$ take two outside
points and two points in $P$ whose join misses the
direction of their difference. Such a pair exists
by a triangle in $P$. For $m\ge9$ take three
independent points in $P$ and one outside.
In each case at least six points of $P$ and at
least four outside remain. Keep six in $P$ and
three noncollinear outside. No other plane can
contain more than six of these nine. The frame
observation applies.

For $m\le5$ a frame already exists. Otherwise in
coordinates of any basis every other point has
support two or three. There are at most six of
support two, so some point has support three.
This gives a plane containing a quadrangle.
Normalize two outside points as before. The
direction of their difference lies on a joining
line of every triple of the quadrangle. It must
therefore be the intersection of two opposite sides.
In coordinates of the frame in that plane the three
such diagonal points are independent in characteristic
five. The directions of differences of three
noncollinear outside points are distinct and dependent,
a contradiction. We may thus keep a frame, reserve
a basis among the remaining at least nine points,
and enlarge the frame to nine outside the reserved
basis. This completes the seven-check case.

\section{Four checks in the sixth projection}\label{six7}

For $q=6$ the bounds give $c\le4$, $k\ge7$ and
$w\le2k+13$. The prefix tests leave at three checks
only $2223333333$, solved in \cite[Proposition~4.1]{Cubic},
and nothing below that. At four checks and no units
there are at least six doubles. If there are units, we
must have $k=7$, $w=27$ and one of the three rows below.
These small integer enumerations also follow from
\texttt{profiles.py}.

\subsection{One to three units}\label{heights}

Project the check columns from a unit. The ten remaining
columns give distinct points of the projective plane.
Indeed a dependence of two of the images would lift to
one of weight at most seven. Three collinear points have
weight at least seven, and four have weight at least
eleven, by the two support tests. In the following table
the pattern includes the removed unit. The last four
columns count configurations by the dimension of the
span of the linear tests before any identification.
\begin{center}
\begin{tabular}{crrrrr}
\toprule
Weights&Configurations&4&5&6&7\\
\midrule
$11133333333$&7350&0&0&1796&5554\\
$11223333333$&4428&0&78&1115&3235\\
$12222333333$&51582&45&478&12022&39037\\
\bottomrule
\end{tabular}
\end{center}

Take the four lightest remaining positions as a
projective frame, choosing within ties. With four doubles
no three of them are collinear. With one remaining unit
and two doubles the line through the doubles contains
at most one triple, and the joins of the unit with
either double contain none. With two remaining units
the line through them contains no triple and each line
through either unit contains at most two triples. Thus
one can select two triples completing the frame.

Write $L_i$ for the ten column forms in three variables
$X_1,X_2,X_3$. The original columns have forms
$L_i+h_i Z$ with the removed column $Z$. Clear the
first three heights by a shear. In the same notation
as the coefficient test, we seek a nonzero value at
\[
     [X_1^4 X_2^4 X_3^4 Z]\prod_{i=1}^{10}(L_i+h_iZ)^{e_i},
 \qquad \sum e_i=13,\quad 0\le e_i\le 4-p_i ,
\]
where $p_i$ refers to the remaining positions.
Then use exponent three at the removed unit. These are
linear tests on the last seven heights. We can also
increase the exponent bound by two at one triple, by
identifying its three labels. With these further tests
the dimension is seven in every case. If all heights were
zero, the five lightest remaining positions would be
in rank three and have weight eleven, contradicting
the pencil bound. Thus the tests prove solvability.

Here is the calculation of \texttt{heights.cpp}. Take
the frame to the three coordinate points and their sum
and choose the six remaining points among the other
twenty-seven, in increasing index order within each
weight. Test the three and four smallest weights on
each affected line. The initial exponent budget sums
to fourteen. Remove one unit of exponent, or after the
increase remove three in all possible ways. Evaluate
the first variation by summing on projective points as
in \cite[Section~5.2]{Cubic}, retaining the contribution
at a single zero factor of exponent one. Eliminate
modulo five until the seven-dimensional span is reached.

\subsection{No units}

Every three double columns are independent and every
five span four dimensions by the support tests. This
remains true when one of the columns is a triple. With
at least nine doubles use the nine-column test
\cite[Proposition~4.1]{Res}. The excess is at most five,
so at most one group has size above four, and then at
most seven. Apply Lemma~\ref{heavy} to leave a permitted
value there. With eight doubles the second calculation
of \cite[Section~5.2]{Cubic} applies. That is, use
exponent two on each of the eight or lower one to one
and raise another to three. A nonzero linear test for
the latter increase can be met using the double columns
since they span. A group larger than four now has size
five, so Lemma~\ref{heavy} still applies with the one
specified double if needed.

With seven doubles there are four or five triples, or three
triples and a group of four. Identify a pair in one
triple to use as the eighth column. In case an increase
to exponent three is needed it can be on one of the
seven doubles, since they span. One can make the two
identifications together. Indeed the difference of the
specified double and the difference space of the triple
span dimension two or three. In dimension three their
span has at most two marks, by adjoining the
representatives and using slack three. The three
differences in the triple have distinct directions
modulo the specified difference. In dimension two
the whole span is already unmarked by girth.
Thus in either case there is an unmarked choice.

Six doubles require five triples. Use one triple as
a seventh position with exponent two after identifying
a pair. For the seven forms put $P=\prod L_i$ and
let $\Lambda$ take the coefficient at $(4,4,4,4)$.
By \cite[Section~5.2]{Cubic} the form
\[
       Q(v,w)=\Lambda(P^2(v^{\mathsf T} X)(w^{\mathsf T} X))
\]
has rank at least three. We may test it on any two
of the other four triple columns, allowing equality.
For equality we need one pair identified in each of
two specified triples. Their difference spaces have
sum of dimension three or four, since the six labels
have rank at least five. Adjoining two representatives
gives at most one or three marks in that sum,
respectively. In dimension four each mark can obstruct
only one of the nine choices. In dimension three a mark
is in neither difference space by girth. For a fixed
first pair at most one of the three choices of second
pair is obstructed by it. Thus the required unmarked
choice exists, and the two-difference test of
Section~\ref{identifications} suffices.

If every test vanishes the four columns span a totally
isotropic space of dimension at most two. As any triple
position can be used as the seventh, all five lie on
a line. They are distinct since any two weigh six.
Solve modulo that line on the six doubles. The two
rows there have minimum support three, so this is
possible as in Section~\ref{seven}. Identify a full
triple and a pair in another of the five triples by
\cite[Lemma~9.1]{Polar}. Its proof uses only the
properness of the small spans and the slack and girth
bounds available here. The local witness follows by
Section~\ref{identifications}. The five directions on
the line now permit exponents $3,2,1,1,1$. Their
product is nonzero on just one projective point of the
dual line and hence gives a nonzero coefficient.
This excludes $q=6$.

\section{A circuit in the last projection}\label{circuit}

The ten profiles for $q=7$ all have $c=1$,
$k=4$ or $5$, and weights less than eight. The two
lightest groups have weights $3,5$ or $4,4$. The
third lightest has weight at most five. The projected
directions form a circuit since the single check
has no zero column by distance. In particular there
is a weight-eight evaluation word supported on
the two lightest groups $A,B$.

Let $H_0$ be its kernel and normalize the active
labels to value one. Use the construction of
\cite[Proposition~7.1]{Crit}, also used in
\cite[Section~8]{Polar}. It identifies four in
one group or a triple and a pair in different
groups. The selection uses only girth, slack three,
slack four in rank seven and independence of the
two active directions. The three differences span
a three-space $K$ in $U$ containing no inactive
label. The sum $h_0$ of the five remaining active
representatives is in $H_0$ and has nonzero image
modulo $U$, since the counts in the two groups
are positive and sum to five. This image is distinct
in direction from every inactive group by the
circuit property.

In $H_0/K$ we now have $44$ inactive labels and
$h_0$, in ambient dimension $22$. A witness would
give five values of nonzero sum on the representatives.
They would omit a field element, so shifting by the
original word would give a witness on $M$.
For $K\subsetneq F\subsetneq H_0$ the new surplus is
\[
                    6-\delta(F)+\mathbf 1_{h_0\in F}.
\]
Adjoining the merged groups gives slack at least
five for $F$ in the case of four and at least four
in the case of the triple and pair. For the latter
the bound improves to five when $\dim F=5$ by the
rank-seven result. If the enlarged space is the
whole space then $\operatorname{codim}_V F=2$, so
$d_2$ gives slack at least eight. At $\dim F\ge16$
the enlarged space has slack at least five if proper,
so $F$ has slack at least six.

Simplify lines. Six directions in a two-space must
include $h_0$. Project further to $H_0/U$. At rank
two the image would have six directions, whereas
there are at most five. At rank one at least five
of the six must have nonzero image, impossible since
only $h_0$ can map to this direction. Hence surplus
two is excluded in dimension two.

Suppose a smallest space of surplus three has dimension
$j$. This is possible only with a triple and pair,
$h_0\in F$ and $\delta(F)=4$. The enlarged space
$S$ has rank $j+5$ and slack three by equality.
Thus $3\le j\le5$. At five apply recognition. At
three and four use the final argument for these
dimensions in \cite[Proposition~7.1 and Section~9]{Crit}.
We spell out the rank change. In $S$ the weight-eight
evaluation restricts to the five merged labels. The
other $2j+2$ labels modulo their span have a witness
by minimality and the surplus test. If a choice does
not kill $h_0$ we have already solved the subspace.
Otherwise there are at least two projective choices
by the leading monomial bound there. They cannot both
extend by zero outside $S$ since $2j+2<d_2$. With a
choice having no such extension the two-axis argument
of \cite[Lemma~2.2]{Fibr} gives rank $28-\dim S\le20$
and maximum surplus one. Indeed the smaller evaluation
uses five positions, so an extension adding at most
one would contradict distance. This excludes these
dimensions as well, since a witness on a maximizing
space extends.

A smallest proper space of maximum surplus two is
covered by the surplus test, since its dimension is
at most twelve by the high-rank estimate. At maximum
surplus at most one, any proper subspace attaining
one can be solved by $\E(21)$. If none exists,
nonpositive total surplus gives affine avoidance.
Thus a blocking list requires no simplification,
rank twenty-two and nonpositive proper surplus.
By \cite[Lemmas~3.1 and~3.2]{Small}, using $\E(21)$
and affine avoidance through order twenty-five, such
a list has minimum evaluation weight at least seven.

But in $H_0/U$ the $k-1$ remaining original groups
form a basis, since they belong to the circuit and
are independent. Kill all but the lightest, giving
a nonzero word of weight at most $5+1=6$ including
$h_0$. This contradiction excludes $q=7$.

\section{Ten checks and a derivative condition}\label{ten}

Only $q=4$, $c=10$, $s=11,12,13$ remains. Indeed
$b=20-s\le9$ and $b\le6$ was treated in
Section~\ref{peeling}. We have $k=17-h$, $e\le s-11$.
At eleven units keep all the doubles, at least twelve.
At twelve keep all doubles, at least ten, fixing a
possible triple to a permitted value. At thirteen keep
all doubles and triples, fixing a possible group of
four. There are at least eight doubles here.
Use $H=(A,B)$ for the retained check matrix, with
$A$ on the units and $B$ on the remaining positions.
The rank of $A$ is ten, since eleven units in rank
nine give a pencil of weight at most eleven.
Put $r=\rk B$,
\[
      W=\{v\in\F_5^s:Av\in\operatorname{im}B\},
      \qquad K=\ker B,\qquad \dim W=r+s-10 .
\]
Thus $W$ consists of the shifts on unit positions
coming from $\ker H$.

\subsection{Bounds on the two parts}

For $1\le p\le6$, any $p$ independent rows vanishing
on at least $p-1$ common doubles involve at least
\begin{equation}\label{unitbound}
                             s-12+2p
\end{equation}
unit positions in their union of supports. Otherwise
$13-2p$ common zero units and $p-1$ common zero
doubles lie in rank at most $10-p$, giving a pencil
on at most eleven labels. In particular this bound
holds on relations among coordinate forms on $W$.

If eight doubles lie in rank four, solve the quotient
by this four-space first as in \cite[Section~7.1]{Cubic}.
Take any solution of the quotient equations and vary
it by their kernel. The coordinate forms on the kernel
at the remaining positions are nonzero. Indeed on
the retained matrix a row word of weight one is impossible
by \eqref{unitbound} at $s=12,13$, and by minimum
support three at $s=11$. If $p$ is the dimension of
the relations supported in a subset of $u$ units and
$v$ nonunits, the surplus there, with original weights,
is
\[
             2p-u+\#\{\text{triples there}\}\le1
\]
by \eqref{unitbound} for $p>0$ and the presence of
triples only at $s=13$. When $p=0$ the surplus can reach two,
since the subset can contain two triples. Homogenize,
keeping distinct exclusions within each position.
A subspace containing the homogenizing label loses
one unit of surplus relative to its projection, so
has surplus at most one. A subspace missing that
label projects injectively and contains at most one
lift per position. Its surplus is at most
$2p-u-v\le1$, using \eqref{unitbound} when $p>0$.
The homogenized rank is at most $k+1\le18$. Apply
$\E(21)$ and complete on the eight doubles by
\cite[Section~5.2]{Cubic}. Any five doubles span
at least four by the pencil bound, so we may take
$r\ge5$.

Likewise eleven doubles in rank five, without eight
in rank four, allow us to solve first in the quotient
and then on those eleven by \cite[Lemma~5.2]{Cubic}.
They span the five-space and no functional there
can be supported on one. Hence for $s=11$ we have
$r\ge6$. Call a column of $B$ a coloop if its
deletion lowers $r$, equivalently if the corresponding
coordinate on $K$ vanishes. When $s=11$ and $r=6$
there is no coloop, and at most one pair of coordinate
forms on $K$ is proportional. Indeed two distinct
such pairs give independent relations supported on
their union, so at least eight doubles would lie
in rank at most four.

\subsection{Coefficients in the truncated ring}

Use free variables $X$ on $\ker A$, with basis
matrix $U_0$, and variables $Y_j$ for the remaining
coordinates. Choose $C$ with $AC=-B$. On the units
the homogeneous solution is $U_0X+CY$. In
the ring with every variable's fifth power zero put
\begin{equation}\label{product}
 P(X,Y)=\prod_{i=1}^s (U_0X+CY)_i,\qquad
                 F_\alpha(Y)=[X^\alpha]P(X,Y).
\end{equation}
Any term with exponents on the $Y$ variables smaller
than their permitted list sizes suffices for a solution,
since the $X$ variables range over all five elements.
Indeed for any target add a particular solution and
take the product of the unit forms minus their forbidden
values. Apply the Combinatorial Nullstellensatz to a
top monomial as in \cite[Section~8]{Cubic}.

When $s=11,12$ there are only doubles in $B$.
Thus every term in a failure has an exponent four
or at least two exponents three among the $Y_j$,
by the freedom of a single identification. For
$v\in K$ write $Cv=U_0\lambda$. Since differentiation
respects the ideal of fifth powers, we have
\begin{equation}\label{dif}
 \partial_v F_\alpha =
     \sum_i(\alpha_i+1)\lambda_i F_{\alpha+\mathbf e_i},
\end{equation}
using zero for coefficients outside the exponent box.

\begin{lemma}\label{derivative}
For $s=11,12$ every term of $F_\alpha$ of degree at
most seven in $Y$ uses at least four coloop factors
with multiplicities. For $s=11$ and $r=6$ we have
$F_4=F_3=0$.
\end{lemma}
\begin{proof}
Proceed in increasing $Y$-degree. Fix a monomial in the
coloop variables of degree at most three and take its
coefficient $G$ in $F_\alpha$. By \eqref{dif} and
induction, all derivatives of $G$ along $K$ vanish.
Over an infinite extension we can choose a direction
in $K$ nonzero at every noncoloop and rescale those
variables to make its entries one.

If $G\ne0$, fix a support of maximum cardinality
of a term in $G$. For an exponent vector $\gamma$
on this support write $c_\gamma$ for the coefficient
times $\prod\gamma_j!$, with zero outside the box.
For every positive vector $\beta$ on the same support
of degree $\deg G-1$ we have
\begin{equation}\label{lower}
                       \sum_j c_{\beta+\mathbf e_j}=0 .
\end{equation}
The other possible terms of the derivative would have
more positions in their support.

If the coloop monomial has degree three, $G$ has
degree at most four and every term needs an exponent
at least three. Lowering a largest exponent in
$(3),(4),(3,1)$ excludes these possibilities by
\eqref{lower}. Otherwise the possible exponent
patterns through degree seven are
\[
 (4,1,\ldots,1),\qquad (4,2),\qquad
 (4,2,1),\qquad(3,3),\qquad(3,3,1),\qquad(4,3).
\]
The first, second and last are excluded by lowering
the four in the first and the other exponent in the
second and last. Now $(3,2)$ excludes $(3,3)$.
On three positions the equations at $(4,1,1)$
make the values at permutations of $(4,2,1)$
antisymmetric in the last two slots. Those at
$(3,2,1)$ equate them to the negatives of the
corresponding $(3,3,1)$ values, making them symmetric
in the first two slots. The two ways of interchanging
the first and last by three adjacent interchanges
give opposite signs. Thus all these values vanish.

At $s=11$, $r=6$ the first assertion gives $F_4=0$.
For $F_3$ of degree eight use the same maximum support
argument and now use every direction in $K$. Thus
\eqref{lower} holds as a vector identity when each
summand is multiplied by the corresponding coordinate
form on $K$. They are nonzero with at most one
proportional pair.
\begin{itemize}
\item $(4,1,1,1,1)$ is excluded as before. On four
positions the possibilities are $(4,2,1,1)$ and
$(3,3,1,1)$. At $(3,2,1,1)$ a nonzero contribution
requires the first two positions to be the proportional
pair. At $(4,1,1,1)$ this leaves at most one summand,
excluding both patterns.
\item On three positions first consider $(4,2,2)$.
At $(4,1,2)$ a nonzero coefficient requires the last
two coordinates to be proportional. Then at $(3,2,2)$
the first is independent of the other two, excluding
$(4,2,2)$ again. Now $(4,2,1)$ excludes $(4,3,1)$
and using $(3,2,2)$ with each of the two threes
in turn excludes $(3,3,2)$, since they would both
have to be proportional to the remaining coordinate.
\item Finally $(4,4)$ is excluded by $(4,3)$.
\end{itemize}
These exhaust the remaining patterns.
\end{proof}

\section{Eleven units}\label{eleven}
Write $u$ for a generator of $\ker A$. It has weight
at least eight. There are at least two noncoloops
of $B$, since its kernel is nonzero and every three
double columns are independent. For two noncoloops
let $b,c$ be their lifts in $C$, and put
$S=\spn{u,b,c}\subset W$. Their images under $A$
are independent, so this has dimension three.
Call the corresponding parameters $X,Y,Z$. The two
doubles have forms $Y,Z$.

For a single noncoloop, the pencil along $u$ and
its lift has at most thirteen positions, counting
that double. Hence at most one unit coordinate is
zero on both vectors. If there is a choice of two
noncoloops for which all units on $S$ are nonzero
as forms, take such a pair and put $m=11$. Otherwise
every pair misses a position, necessarily the same
for all noncoloops. Denote that position by $l$.
Drop it and put $m=10$. Denote by $W'$ the remaining
projection of $W$, retaining the same notation for
$u,b,c,S$ after this projection. The dimension of
$S$ remains three.

In both cases consider the product
\[
        R_v=\prod_{i=1}^m(u_iX+b_iY+c_iZ+v_iT)
\]
modulo fifth powers. For every $v\in W'$ we claim
\begin{equation}\label{elevencondition}
         [X^4T^j]R_v=0\quad(0\le j\le m-8).
\end{equation}
At $m=11$ use Lemma~\ref{derivative}. Write $v$ as
a combination of $u$ and the lifts. The two selected
double columns are noncoloops, so all coloop variables
are multiples of $T$. Translating $X$ by a multiple
of $T$ does not affect the fourth coefficient.

At $m=10$, the dropped unit has form $\ell$ involving
only coloop variables. It uses at least two by minimum
row support three on the original system. Write $F_4=\ell G$
where $G$ is the coefficient at $X^4$ with this factor
omitted. All terms in $G$ have coloop degree at least
three, since multiplication by $\ell$ is injective
in coloop degrees below three even after truncation.
This proves \eqref{elevencondition}.

\subsection{Enumerating the shift spaces}

The $m$ points of the unit forms on $S$, with two
copies each of $Y,Z$ added, have multiplicity at most
$m-8$ at a point and $m-4$ on a line, by the two
support bounds. At least eight of the unit points,
with multiplicity, are in the affine chart where the
coefficient of $X$ is nonzero. They contain a
noncollinear triple since $m-4\le7$. We may make any
affine change of that chart. Indeed it induces a linear
change in $Y,Z$ and translation of $X$ by a linear
combination of $Y,Z$. In the truncated ring it preserves
the conditions on the coefficient of $X^4$. It also
preserves the joint vanishing of the third and fourth
coefficients. Individual scalings of labels simply
scale the corresponding shift entries too.

The calculation in \texttt{eleven.cpp} is as follows.
Distinguish the line at infinity, but require only that
there exist two distinct points on it where two copies
each can be added within the bounds. The affine
multiplicities can be put in lexicographically greatest
order under the affine group, with the origin, $(1,0)$
and $(0,1)$ first. Enumerate their three positive
multiplicities in nonincreasing order. Later points on
the first two points' join have multiplicity at most
the second and all others at most the third. Add in
nondecreasing point order with these restrictions.
Reject if sending another ordered affine frame to the
fixed one increases the multiplicity vector. Under
the stabilizer take the greatest vector of the remaining
multiplicities on the line at infinity. Check all six
possible augmentation points on that line, requiring
at least two feasible ones. Their simultaneous addition
is allowed since they share only that line, which has
at most $m-8$ units. Testing \eqref{elevencondition}
at $j=0$ gives the second count below.
\begin{center}
\begin{tabular}{crrrrr}
\toprule
$m$&Lists&After $j=0$&Points tested&Points passing&Four-spaces\\
\midrule
10&31991&529&60399&8492&3\\
11&196623&9825&13395200&576649&2052\\
\bottomrule
\end{tabular}
\end{center}

Impose $j=1$ as linear equations in $v$, and fix zero
shift on the three affine frame positions to take a
complement to $S$. For each projective point of this
space check the remaining equations. These checks can
be done by replacing each set of $j$ factors by the
corresponding entries of $v$ and multiplying the
remaining linear forms. Enumerate all four-dimensional
subspaces among the passing points by reduced row echelon
bases in free coordinates. When adding a row check the
row and every sum of an old normalized point with a
nonzero multiple of the new row. This visits each
possible basis since pivots increase and earlier rows
are zero in later pivot columns. The table gives totals,
and the maximum numbers of four-spaces at a single
list are one and six, respectively.

In both cases $\dim W'\ge7$, since $r\ge6$ and when
$m=10$ there are coloops so $r\ge7$. As $W'/S$ must
be among the passing points, $\dim W'=7$. Indeed a
five-dimensional space contains $781$ four-spaces.

\subsection{Testing the four-spaces}

At $m=11$ we have $r=6$. On $W$ the product of the
eleven unit coordinates has zero third and fourth
coefficients on the parameter along $u$, modulo fifth
powers. This follows from Lemma~\ref{derivative}
by substitution, since $u$ and the lifts span $W$.
For each four-space extend $u,b,c$ by its four basis
vectors and multiply the eleven factors in the resulting
seven variables. Of the $2052$ cases, $1037$ have
the two vanishing coefficients. In all of them exactly
five of the eleven columns are coloops of the seven-row
matrix, tested by deletion and elimination. This leaves
six positions in rank two, giving four independent
relations on just six units. But \eqref{unitbound}
requires seven.

At $m=10$ we have $r=7$ and $\dim W=8$. There are
exactly two coloops of $B$, since deleting three would
put at least nine doubles in rank four. Normalize their
variables $x,y$ to make $\ell=x+y$. We show that $G$
has no term of coloop degree three. The coloop-degree-four
part of $F_4$ has only pure fourth powers of $x,y$
with coefficients on the other variables. Indeed a term
with $x^2y^2$ would have only degree three remaining
and be allowed by the coefficient test. At $x^3y$ and
$xy^3$ only pure cubes can remain, and their coefficients
are killed by \eqref{dif} since $K$ is nonzero at each
noncoloop position. Thus, writing $G_3$ for the part
of coloop degree three, comparison in $(x+y)G_3$ gives
\[
                  G_3=D(x^3-x^2y+xy^2-y^3)
\]
for some coefficient $D$ on the other variables.

Since the projection to $W'$ has kernel of dimension
one, $W$ contains the coordinate vector at $l$.
Lift it to the $X$ and double parameters. Its coloop
component $(\alpha,\beta)$ is nonzero because $\ell$
takes value one. Differentiation along this lift kills
the product with the $l$ factor omitted. Taking $X^4$
shows that the corresponding derivative on the double
variables kills $G$, since an $X$ derivative cannot
contribute to $X^4$. In coloop degree two this leaves
the derivative of $G_3$ along $(\alpha,\beta)$.
The three coefficients $3\alpha-\beta,2\beta-2\alpha,
\alpha-3\beta$ cannot all vanish. Thus $D=0$.

It follows that \eqref{elevencondition} also holds for
$j=3$. On each of the three four-spaces in the first
row the product in seven variables has a nonzero term
with $X$ exponent four and total degree three in the
four added variables. The latter degree is below five,
so this contradicts vanishing for every $v\in W'$.
This finishes the case of eleven units.

\section{Twelve or thirteen units}\label{lines}

We construct a three-space $S\le W$ with strong
vanishing conditions on shifts. For $s=13$ take
$S=\ker A$. For $s=12$ we will use $\ker A$ and a
lift of one noncoloop.

\subsection{Existence of a noncoloop at twelve}

If all doubles are coloops then $r=t=10$ and
$W=\F_5^{12}$. By Lemma~\ref{derivative} and the
coefficient test, $F_{(4,4)}$ on the ten double parameters
is a sum of pure fourth powers. It descends to the same
kind of expression on $W$, using ten independent linear
forms. More explicitly, with $u,v$ spanning $\ker A$
put
\[
      R(w)=[X^4Y^4]\prod_{i=1}^{12}(u_iX+v_iY+w_i).
\]
Translating $X,Y$ by linear forms in the $w_i$ does not
change this coefficient. Indeed any exponent between
five and eight gives zero binomial coefficient at four,
and a term with exponent above eight cannot contribute.
Thus $R$ is invariant under translation by $\ker A$ and
equals that sum of fourth powers, since the double lifts
complement $\ker A$. But $R$ is squarefree in $w$.
Its second derivatives in individual coordinate directions
vanish. The squares of independent linear forms are
independent, so the fourth powers must all have zero
coefficients.

This is impossible. Any five of the binary factors
$u_iX+v_iY$ span by distance eight. We can choose
eight with nonzero product modulo fifth powers.
At each step before the eighth, a nonzero homogeneous
element of degree below eight cannot be annihilated
by both variables in the truncated ring, as is seen
on monomials. At least five factors are still available.
The chosen product then gives a nonzero coefficient in
$R$ indexed by the four unchosen entries.

\subsection{Simultaneous restrictions}

At $s=12$ use the three-space specified above.
Write $a_i$ for the $s$ unit forms on $S$, as columns
of length three. At twelve also adjoin two copies of
the third coordinate form, recording the chosen double.
The resulting total weight $N$ is fourteen or thirteen
for $s=12$ or $13$ respectively. At each point the
weight is at most $N-12$ and on each line it is at most
$N-8$ by the two support tests. There are no zero forms.
Indeed they would count at every point, in particular at
the marked double when there is one.

For a monomial $f$ in three variables define
\begin{equation}\label{sumtest}
 R_{j,f}(w)=[T^j]\sum_{x\in\PG(2,5)}
            f(x)\prod_{i=1}^s(a_i^{\mathsf T}x+w_iT).
\end{equation}
We claim vanishing for all $w\in W$ in the following
ranges.
\[
\begin{array}{c|cc}
 s&j&\deg f\\
 \hline
 12&0,1,2,3&j\\
 13&1,2,3&j-1
\end{array}
\]
The polynomial in $x$ being summed is homogeneous of
degree twelve, so the sum is a nonzero scalar times its
coefficient at $(4,4,4)$ by the power sums. In particular
the tests are independent of the projective representatives.

At twelve let the parameters on $S$ be $X,Y$ on
$\ker A$ and $Z$ along the noncoloop lift. Write $w$
in the span of the kernel and all lifts. In a term
contributing to \eqref{sumtest}, if the exponents of
$X,Y$ in \eqref{product} are $\alpha$, the degree
$12-|\alpha|$ on the doubles is at most $4+j\le7$.
Indeed the contributions from the doubles can only
use $Z$ and $T$. Every coloop variable is a multiple
of $T$. Thus Lemma~\ref{derivative} gives the claim,
working modulo fifth powers since only lower exponents
are extracted.

At thirteen all terms in \eqref{product} with degree
at most three on the nonunits vanish. Otherwise at
most one pair or one triple needs to be identified.
An exponent three needs a four-element list. An exponent
two needs a three-element list and leaves degree at
most one on all other nonunits. Thus a nonzero term
would solve the problem. The claim follows on expressing
$w$ by the kernel and lifts as before.

\subsection{Extension by shifts}

Each set of five unit coordinates has rank at least
three on $W$, since three independent relations there
would violate \eqref{unitbound}. We will require
this only on lines of the configuration of the $a_i$.

The calculation in \texttt{lines.cpp} uses the plane
enumeration of \cite[Section~3]{Polar} with no additional
cubic compatibility restriction. It enumerates all
multisets of length fourteen or thirteen at the above
point and line bounds up to projectivity, as in
Section~\ref{nineext}. A frame exists since a line
plus one point can carry at most $2N-20<N$ positions.
At length fourteen each doubled point is tried for
the marked pair, leaving twelve units. Repeated visits
to a unit configuration are allowed. Use the full set
of tests \eqref{sumtest} so the choice of basis for $S$
does not matter.
\begin{center}
\begin{tabular}{crrrrr}
\toprule
$s$&Lists&Visits&Constant&Quadratic ranks&Enough points\\
\midrule
12&79224&222220&45980&1456&1037\\
13&611&611&611&49&13\\
\bottomrule
\end{tabular}
\end{center}

The last three columns count visits retained after the
respective tests with the supplied representatives. Impose the constant condition if any
and then the linear equations on $w$, setting three
coordinates to zero at an independent triple to choose
a complement to $S$. Say the remaining space has
dimension $m$. Since $r\ge5$, $W/S$ must have dimension
at least $j_0=s-8$. For each quadratic compute the rank
of the symmetric matrix on this complement and discard
if greater than $2(m-j_0)$ or equal with nonsquare
determinant on the nonsingular part. Indeed a totally
isotropic $j_0$-space forces this rank bound, and at
equality the nonsingular part is split with square
determinant since $-1$ is square at five. This includes
the zero-rank case with empty determinant one.
Enumerate the projective points passing every quadratic
and cubic condition there. We need at least $P_{j_0}$
of them, where $P_b=(5^b-1)/4$.

For each line of the unit configuration carrying five
or more positions, the restrictions of $S$ on the line
have rank two. At least $P_{j_0}-P_{j_0-1}$ passing
points must increase this rank, by applying the
five-coordinate observation to $W$ and using a
$j_0$-space in $W/S$ or the larger actual dimension.
For the first $l$ such lines, with $l$ the smaller of
four and their number, at least $P_{j_0}-lP_{j_0-1}$
points must increase it on all $l$. Indeed in actual
dimension $b\ge j_0$ the lower bound $P_b-lP_{b-1}$
only increases. Each of these points must have at
least $P_{j_0}-1$ other passing points such that
their entire joining line passes. Test this by the
four further projective combinations of a pair.
At twelve units the individual line counts exclude
$866$ visits and the joint test the remaining $171$.
At thirteen the corresponding counts are one and twelve.
No visit survives. This excludes the final ten-check cases.

\section{Conclusion and verification}

All rows of the profile table are excluded.
In particular $q=4,c=10$ is exhausted by
Sections~\ref{peeling}, \ref{eleven} and~\ref{lines},
and the seven-check case at $q=5$ by Section~\ref{seven}.
The homogeneous assertion follows in order twenty-six.
Apply the fixed-order equivalence \cite{RSI,Piv} and
the earlier result \cite{Cubic} in lower orders to
obtain Theorem~\ref{main}.

The driver \texttt{replay.py} checks the profiles, tests
the affine transfer on matrices and reproduces all six
tables. Section~\ref{seven} uses \texttt{ranks.cpp},
\texttt{extension.cpp}, \texttt{space.cpp} and \texttt{norm.h}.
The geometric coverage is proved above. In
Section~\ref{lines}, individual quadratic ranks can
depend on the frame fixed by \texttt{frames.h}, though
simultaneous vanishing does not.

In Lean~4, \texttt{Combine.lean} verifies the substitution
by retraction, its effect on the ideal of equations and
preservation of forbidden monomial ideal membership.
\texttt{Bounds.lean} checks estimates including the
heavy-group and homogenization bounds.
\texttt{Lower.lean} verifies cancellation for permutations
of $(4,2,1)$ and the two-coloop derivative calculation.
The remaining reductions and enumerations at five are
outside Lean.

\section*{Contributions}
Nazeeh Abdul-Hadi initiated and directed this investigation.
He specified the starting problem in dimension fifteen,
the reduction to ranks eleven and twelve with one
extra form and the requirement of independent verification.
OpenAI Codex developed the arguments, manuscript, programs
and formal checks. Separate Codex sessions within the
project reviewed the proofs and computations.

\end{document}